\documentclass[reqno, 11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,microtype,xcolor,xurl,enumerate}
\usepackage{capt-of}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{needspace}
\usepackage[normalem]{ulem}

\usepackage[margin=1.05in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\ind}{\mathbf{1}}
\DeclareMathOperator{\disc}{disc}

\title[Irreducibility for symmetric Rademacher matrices]
{Unconditional irreducibility of characteristic polynomials
of symmetric Rademacher matrices}
\date{\today}

\author[T.~Hu]{Tao Hu}
\address{Department of Information, Risk, and Operations Management, McCombs School of Business, The University of Texas at Austin, Austin, TX 78712, USA}
\email{tao\_hu@utexas.edu}

\author[Q.~Tang]{Quanyu Tang}
\address{School of Mathematical Sciences, University of Science and Technology of China, Hefei 230026, P. R. China}
\email{tangquanyu827@gmail.com}

\begin{document}

\begin{abstract}
We prove that the characteristic polynomial of an $n\times n$ symmetric Rademacher matrix is irreducible over $\mathbb Q$ with probability $1-O(\exp(-c n^{1/4}))$ for some absolute constant $c>0$. The proof combines the zero-free half-plane for Dedekind zeta functions of Cureton and Thorner with the finite-field rank distribution theorem of Ferber, Jain, Sah, and Sawhney.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:introduction}

The arithmetic structure of the eigenvalues of an integer matrix is
encoded by its characteristic polynomial. Irreducibility over \(\Q\)
means that the matrix has no nonzero proper invariant subspace defined
over \(\Q\). For a real symmetric matrix, all eigenvalues are real,
but this does not determine whether they belong to a single
irreducible polynomial over \(\Q\). The question is particularly
natural for a symmetric matrix whose independent entries are random
signs.

For matrices with all entries independent, the conjecture that the
characteristic polynomial is usually irreducible goes back to
unpublished work of Babai in the 1970s and was raised again by Vu and
P.~M.~Wood in 2009; see Vu's account
\cite[Section~11]{Vu}. A major advance in the study of related random
polynomials was the work of Breuillard and Varj\'u \cite{BV}. They
connected factorization over \(\Q\) with averages of root counts modulo
primes, using prime ideals in the fields generated by individual roots.
Eberhard \cite{Eberhard} adapted this method to characteristic
polynomials of matrices with independent entries, under the extended
Riemann hypothesis. Here the extended Riemann hypothesis means the
Riemann hypothesis for the Dedekind zeta function of every number field.
Eberhard also raised the symmetric case
\cite[Section~1.4]{Eberhard}.

We consider the following precise question.

\begin{problem}
\label{prob:irreducibility}
For each \(n\geq1\), let \(A_n\) be a symmetric \(n\times n\) matrix
whose entries on and above the diagonal are independent and take the
values \(1\) and \(-1\), each with probability \(1/2\). Is
\[
 \lim_{n\to\infty}
 \Prob\bigl(\det(tI_n-A_n)\text{ is irreducible in }\Q[t]\bigr)=1?
\]
\end{problem}

Ferber, Jain, Sah, and Sawhney \cite[Theorem~1.1]{FJSS} answered this
question under the extended Riemann hypothesis, with an exceptional
probability of order \(\exp(-c n^{1/4})\). Their main contribution was
a uniform theorem for the ranks of \(A_n-\lambda I_n\) over finite
fields, valid for primes as large as \(\exp(\eta n^{1/4})\).
We combine that rank theorem with the zero-free theorem of Cureton and
Thorner \cite{CT} to obtain the same scale of error without the
Riemann hypothesis.

\begin{theorem}
\label{thm:main}
There are absolute constants \(c,C>0\) such that, for every \(n\geq1\),
\[
 \Prob\bigl(\det(tI_n-A_n)\text{ is reducible in }\Q[t]\bigr)
 \leq C\exp(-c n^{1/4}).
\]
\end{theorem}

Theorem~\ref{thm:main} answers Problem~\ref{prob:irreducibility}
affirmatively. Its analytic input is the following result of
Cureton and Thorner \cite[Theorem~1.1]{CT}.

\begin{theorem}
\label{thm:zero-free}
For every number field \(K\), its Dedekind zeta function satisfies
\[
 \zeta_K(s)\ne0
 \qquad\text{if }\Re s>\frac{31}{32}\text{ and }s\ne1.
\]
\end{theorem}

The proof below uses Theorem~\ref{thm:zero-free} as an external result.
The issue is to extract an estimate that is uniform in the degree and
discriminant of \(K\), since the fields arising from the characteristic
polynomial vary with both \(n\) and the matrix. We give this step
explicitly. In fact, any fixed zero-free half-plane
\(\Re s>1-\delta\), common to the relevant fields, is sufficient.
The use of weaker information about zeros in irreducibility questions
already appears in Breuillard and Varj\'u
\cite[Theorems~5 and~6]{BV}.

Our argument follows the prime-averaging method of
Breuillard--Varj\'u, Eberhard, and
Ferber--Jain--Sah--Sawhney
\cite{BV,Eberhard,FJSS}. We make one modification to the statistic
being averaged. For a fixed symmetric integer matrix \(A\), we use
\[
 S_A(p)=\sum_{\lambda\in\F_p}
            \dim_{\F_p}\ker(\overline A-\lambda I_n),
\]
where \(\overline A\) is the reduction of \(A\) modulo \(p\).
Away from explicitly controlled primes, this statistic counts
linear factors with their multiplicities. Its prime average therefore
approximates the number of rational irreducible factors counted with
multiplicity. By contrast, averaging distinct roots detects only
distinct irreducible factors. This modification incorporates proper
powers directly and removes the separate simple-spectrum argument
used in \cite[Appendix~A]{FJSS}.

The finite-field rank estimate is entirely supplied by
\cite[Theorem~1.2]{FJSS}; the zero-free input is entirely supplied
by \cite[Theorem~1.1]{CT}. The purpose of this note is to give their
uniform combination and the multiplicity argument in detail.
Figure~\ref{fig:dependencies} records the dependencies.

\begin{figure}
\centering
\begin{tikzpicture}
\tikzset{
 box/.style={draw,rounded corners=2pt,align=center,
             text width=3.65cm,minimum height=1.05cm,
             inner sep=5pt,font=\small},
 arrow/.style={-{Stealth[length=2mm]},semithick}
}
\node[box] (zero) at (0,0)
 {Zero-free theorem\\Theorem~\ref{thm:zero-free}};
\node[box] (algebra) at (4.45,0)
 {Factors and discriminants\\
 Lemmas~\ref{lem:good-primes}--\ref{lem:discriminants}};
\node[box] (rank) at (8.9,0)
 {Finite-field rank theorem\\Theorem~\ref{thm:rank}};
\node[box] (prime) at (0,-1.85)
 {Prime-ideal average\\Lemma~\ref{lem:prime-average}};
\node[box] (factors) at (4.45,-3.45)
 {Average factor count\\Proposition~\ref{prop:factor-average}};
\node[box] (mean) at (8.9,-1.85)
 {Expected eigenspace sum\\Lemma~\ref{lem:expectation}};
\node[box] (main) at (8.9,-5.1)
 {Irreducibility\\Theorem~\ref{thm:main}};
\draw[arrow] (zero) -- (prime);
\draw[arrow] (prime) |- (factors);
\draw[arrow] (algebra) -- (factors);
\draw[arrow] (rank) -- (mean);
\draw[arrow] (mean) -- (main);
\draw[arrow] (factors) |- (main);
\end{tikzpicture}
\caption{The two external theorems and the steps connecting them.}
\label{fig:dependencies}
\end{figure}

\subsection*{Organization}
Section~\ref{sec:algebra} relates finite-field eigenspaces to rational
factors and bounds the relevant discriminants.
Section~\ref{sec:primes} proves the uniform prime-ideal estimate.
Section~\ref{sec:conclusion} combines these statements with the
finite-field rank theorem to prove Theorem~\ref{thm:main}.

\subsection*{Notation}
The letter \(p\) always denotes a rational prime, and
\(\F_p=\Z/p\Z\). We write \(I_n\) for the identity matrix,
\(\ind_E\) for the indicator of a set or event \(E\), and
\(\Prob\) and \(\E\) for probability and expectation.
The symbol \(\log\) denotes the natural logarithm.
The symbols \(O(\cdot)\) and \(\ll\) have absolute
implied constants unless a subscript indicates otherwise.
Empty products equal \(1\). All irreducible factors over \(\Q\)
are taken to be monic. For a number field \(K\), we write
\(\mathcal O_K\) for its ring of integers and
\(D_K=|\disc(K)|\) for its absolute discriminant.

\subsection*{Formalization}

Theorem~\ref{thm:main} has been formalized in Lean~4.
The formalization is available on
\href{https://github.com/QuanyuTang/symmetric-rademacher-irreducibility-palomar}{GitHub}
and registered in the Palomar Registry as
\href{https://palomar-registry.org/entry?id=PALOMAR-2026-11-23-000014\&version=1}{PALOMAR-2026-11-23-000014}.
It uses the formalized zero-free theorem of Cureton and Thorner.

\subsection*{Statement on AI usage}

The authors acknowledge the use of AI tools for exploratory discussions and language refinement during the preparation of this work. ChatGPT assisted in developing certain technical arguments in the proof of the main theorem. OpenAI's Codex assisted with the Lean~4 formalization of the main theorem.

\section{Rational factors and finite-field eigenspaces}
\label{sec:algebra}

Fix a symmetric integer matrix \(A\) of size \(n\), with
\(|A_{ij}|\leq1\). By Gauss's lemma, we may write
\[
 \chi_A(t)=\det(tI_n-A)=\prod_{i=1}^r g_i(t)^{e_i},
 \qquad g_i\in\Z[t],
\]
where the \(g_i\) are distinct monic irreducible polynomials and
the \(e_i\) are positive integers. Set
\[
 d_i=\deg g_i,\qquad M(A)=\sum_{i=1}^r e_i.
\]
Then \(\sum_i e_i d_i=n\), and
\begin{equation}
\label{eq:indicator}
 \ind_{\{\chi_A\text{ is reducible over }\Q\}}\leq M(A)-1.
\end{equation}
Indeed, \(M(A)=1\) holds exactly when \(\chi_A\) is irreducible.

Since \(A\) is diagonalizable over \(\mathbb R\), its minimal
polynomial is the squarefree polynomial
\[
 m_A(t)=\prod_{i=1}^r g_i(t).
\]
Put \(\Delta_A=\disc(m_A)\ne0\). Choose a root \(\theta_i\) of \(g_i\)
and set \(K_i=\Q(\theta_i)\) and \(D_i=D_{K_i}\).
Every conjugate of \(\theta_i\) is real, so each \(K_i\) is totally
real.

For every prime \(p\), define
\[
 S_A(p)=\sum_{\lambda\in\F_p}
          \dim_{\F_p}\ker(\overline A-\lambda I_n).
\]
Distinct eigenspaces form a direct sum, and hence
\begin{equation}
\label{eq:statistic-bound}
 0\leq S_A(p)\leq n.
\end{equation}
For any number field \(K\), let \(P_K(p)\) be the number of prime
ideals \(\mathfrak p\) of \(\mathcal O_K\) with
\(\#(\mathcal O_K/\mathfrak p)=p\).
In particular, \(0\leq P_K(p)\leq[K:\Q]\), including at ramified primes.

\begin{lemma}
\label{lem:good-primes}
For every prime \(p\nmid\Delta_A\),
\[
 S_A(p)=\sum_{i=1}^r e_i P_{K_i}(p).
\]
\end{lemma}

\begin{proof}
Reduction modulo \(p\) preserves the identity \(m_A(A)=0\).
Since \(p\nmid\Delta_A\), the reduction of \(m_A\) is squarefree.
Thus \(\overline A\) is diagonalizable over an algebraic closure
of \(\F_p\). The reductions of the \(g_i\) are squarefree and pairwise
coprime. Each root in \(\F_p\) of the reduction of \(g_i\) therefore
has algebraic and geometric multiplicity \(e_i\). If \(R_{g_i}(p)\)
denotes the number of these roots, then
\[
 S_A(p)=\sum_i e_i R_{g_i}(p).
\]

The discriminant product formula shows that
\(\disc(g_i)\) divides \(\Delta_A\). The discriminant-index identity
gives
\[
 |\disc(g_i)|
 =D_i[\mathcal O_{K_i}:\Z[\theta_i]]^2.
\]
Consequently \(p\) does not divide the index on the right.
Dedekind's factorization theorem
\cite[Chapter~3, Theorem~27]{Marcus} identifies the irreducible
factors of \(g_i\bmod p\) with the prime ideals above \(p\), with
factor degree equal to residue degree. Its degree-one case yields
\(R_{g_i}(p)=P_{K_i}(p)\), proving the identity.
\end{proof}

\begin{lemma}
\label{lem:discriminants}
The discriminants above satisfy
\[
 \log|\Delta_A|\leq n(n-1)\log(2n),
 \qquad
 \sum_{i=1}^r e_i\log D_i\leq n(n-1)\log(2n).
\]
\end{lemma}

\begin{proof}
Every eigenvalue of \(A\) belongs to \([-n,n]\), by the bound
on its row sums. If \(h\) is a monic squarefree polynomial of
degree \(d\) all of whose roots are eigenvalues of \(A\), the
discriminant product formula gives
\[
 |\disc(h)|\leq(2n)^{d(d-1)}.
\]
Applying this to \(m_A\), whose degree is at most \(n\), proves the
first estimate. Applying it to \(g_i\), and using
\(D_i\leq|\disc(g_i)|\), gives
\[
 \sum_i e_i\log D_i
 \leq \log(2n)\sum_i e_i d_i(d_i-1)
 \leq (n-1)\log(2n)\sum_i e_i d_i
 =n(n-1)\log(2n).
\]
\end{proof}

\section{A uniform average over prime ideals}
\label{sec:primes}

Fix the nonnegative weight
\[
 w(u)=48\left(u-\frac12\right)(1-u)
             \ind_{[1/2,1]}(u).
\]
It satisfies \(\int_0^\infty w(u)\,du=1\) and \(0\leq w(u)\leq3\).
Its Mellin transform
\[
 W(s)=\int_0^\infty w(u)u^{s-1}\,du
\]
is entire and has \(W(1)=1\). Moreover,
\begin{equation}
\label{eq:mellin-decay}
 |W(\sigma+it)|\ll(1+|t|)^{-2},
 \qquad \frac34\leq\sigma\leq2.
\end{equation}
To verify this, substitute \(u=e^v\) and integrate twice by parts
on \([-\log2,0]\). The first boundary terms vanish because \(w\)
vanishes at both endpoints; the second boundary terms are bounded
uniformly in the indicated interval of \(\sigma\).

We first record the uniform logarithmic-derivative estimate needed
for the contour argument. Throughout this section \(K\) has degree
\(d=[K:\Q]\) and absolute discriminant \(D=D_K\).
We define its logarithmic-derivative coefficients by
\[
 -\frac{\zeta_K'}{\zeta_K}(s)
   =\sum_{m\geq1}\frac{a_K(m)}{m^s},
 \qquad \Re s>1.
\]

\begin{lemma}
\label{lem:log-derivative}
Let \(0<\delta\leq1/2\), and suppose that every nontrivial zero
\(\rho\) of \(\zeta_K\) satisfies \(\Re\rho\leq1-\delta\).
With \(\sigma_0=1-\delta/2\), one has, for every \(t\in\mathbb R\),
\begin{equation}
\label{eq:log-derivative}
 \left|\frac{\zeta_K'}{\zeta_K}(\sigma_0+it)\right|
 \ll_\delta \log D+d\log(|t|+3).
\end{equation}
\end{lemma}

\begin{proof}
The Euler product gives
\begin{equation}
\label{eq:coefficients}
 0\leq a_K(m)\leq d\Lambda(m),
 \qquad a_K(p)=P_K(p)\log p,
\end{equation}
where \(\Lambda(p^j)=\log p\) for \(j\geq1\) and \(\Lambda(m)=0\)
otherwise. Indeed, for \(m=p^j\), the coefficient divided by
\(\log p\) is the sum of the residue degrees \(f_{\mathfrak p}\)
over prime ideals \(\mathfrak p\mid p\) for which
\(f_{\mathfrak p}\mid j\). This sum is at most \(d\).
It follows that
\[
 \left|\frac{\zeta_K'}{\zeta_K}(2+it)\right|
 \leq d\sum_{m\geq1}\frac{\Lambda(m)}{m^2}\ll d.
\]

Let \(r_1\) and \(r_2\) be the numbers of real embeddings and pairs
of complex embeddings of \(K\), respectively, so that
\(r_1+2r_2=d\). Put
\[
 G_K(s)=
 \bigl(\pi^{-s/2}\Gamma(s/2)\bigr)^{r_1}
 \bigl((2\pi)^{-s}\Gamma(s)\bigr)^{r_2},
\]
where \(\Gamma\) is the gamma function.
The Hadamard product for the completed Dedekind zeta function gives
\[
 \begin{split}
 \frac{\zeta_K'}{\zeta_K}(s)
 ={}&B_K+\sum_\rho
       \left(\frac1{s-\rho}+\frac1\rho\right)
       -\frac12\log D\\
    &-\frac1s-\frac1{s-1}-\frac{G_K'}{G_K}(s),
 \end{split}
\]
where zeros are counted with multiplicity and
\(B_K=-\sum_\rho\Re(1/\rho)\).
These identities are unconditional; see
\cite[Section~2, equations~(2.5)--(2.6)]{GM}.
We do not use the GRH-dependent estimates in that paper.

Take real parts at \(z=2+it\). Since \(0<\Re\rho<1\), the zero
terms have positive real parts and are comparable to
\((1+(t-\Im\rho)^2)^{-1}\).
The preceding Euler-product bound and Stirling's formula therefore
give
\begin{equation}
\label{eq:zero-sum}
 \sum_\rho\frac1{1+(t-\Im\rho)^2}
 \ll \log D+d\log(|t|+3).
\end{equation}

Now subtract the Hadamard identities at
\(s=\sigma_0+it\) and \(z=2+it\).
Both \(B_K\) and the \(1/\rho\) terms cancel. The zero-free
assumption implies \(\sigma_0-\Re\rho\geq\delta/2\), and hence
\[
 \left|\frac1{s-\rho}-\frac1{z-\rho}\right|
 =\frac{2-\sigma_0}{|s-\rho|\,|z-\rho|}
 \ll_\delta\frac1{1+(t-\Im\rho)^2}.
\]
The difference series is thus absolutely convergent and is bounded
by \eqref{eq:zero-sum}. The gamma-factor terms are
\(O(d\log(|t|+3))\), and the rational terms are \(O_\delta(1)\).
This proves \eqref{eq:log-derivative}.
The same argument is uniform for
\(\sigma_0\leq\Re s\leq2\) when \(|\Im s|\geq1\).
\end{proof}

\begin{lemma}
\label{lem:prime-average}
Under the assumptions of Lemma~\ref{lem:log-derivative}, uniformly
for \(x\geq4\),
\[
 \frac1x\sum_p P_K(p)\log p\,w(p/x)
 =1+O_\delta\left(
       (\log D+d)x^{-\delta/2}
       +d x^{-1/2}\log x
       \right).
\]
The implied constant is independent of \(K\).
\end{lemma}

\begin{proof}
Mellin inversion, with absolute convergence on \(\Re s=2\), gives
\[
 \sum_{m\geq1}a_K(m)w(m/x)
 =-\frac1{2\pi i}\int_{\Re s=2}
       \frac{\zeta_K'}{\zeta_K}(s)x^sW(s)\,ds.
\]
Shift the contour to \(\Re s=\sigma_0=1-\delta/2\).
No zero is crossed, and the simple pole of \(\zeta_K\) at \(1\)
contributes \(xW(1)=x\).
The uniform bound at large height established in
Lemma~\ref{lem:log-derivative}, together with
\eqref{eq:mellin-decay}, makes the horizontal integrals tend to zero.
On the new vertical line, \eqref{eq:log-derivative} yields
\[
 \sum_{m\geq1}a_K(m)w(m/x)
 =x+O_\delta\bigl((\log D+d)x^{1-\delta/2}\bigr).
\]

By \eqref{eq:coefficients}, the terms with \(m=p\) are precisely
the prime sum in the statement. All remaining nonzero terms have
\(m=p^j\) with \(j\geq2\), so their total contribution is at most
\[
 3d\sum_{p\leq\sqrt x}\log p
        \left\lfloor\frac{\log x}{\log p}\right\rfloor
 \leq 3d\sqrt x\log x.
\]
Removing them and dividing by \(x\) proves the result.
\end{proof}

\section{From finite-field ranks to irreducibility}
\label{sec:conclusion}

For the matrix \(A\) considered in Section~\ref{sec:algebra}, set
\[
 Z_A(x)=\frac1x\sum_p S_A(p)\log p\,w(p/x).
\]
The following proposition makes the dependence on the matrix uniform.

\begin{proposition}
\label{prop:factor-average}
Let \(0<\delta\leq1/2\). Suppose that, for every \(i\), the function
\(\zeta_{K_i}\) has no zero in \(\Re s>1-\delta\).
Uniformly for \(x\geq4\) and all the matrices \(A\) under consideration,
\begin{equation}
\label{eq:factor-average}
 |Z_A(x)-M(A)|
 \ll_\delta
 n^2\log(2n)x^{-\delta/2}
 +n x^{-1/2}\log x
 +n^3\log(2n)x^{-1}.
\end{equation}
\end{proposition}

\begin{proof}
Lemma~\ref{lem:good-primes} identifies \(S_A(p)\) with
\(\sum_i e_i P_{K_i}(p)\) when \(p\nmid\Delta_A\).
At every prime both quantities lie in \([0,n]\), by
\eqref{eq:statistic-bound} and \(\sum_i e_i d_i=n\).
Replacing one by the other in \(Z_A(x)\) therefore changes its value
by at most
\[
 \frac{3n}{x}\sum_{p\mid\Delta_A}\log p
 \leq\frac{3n\log|\Delta_A|}{x}.
\]
Apply Lemma~\ref{lem:prime-average} to each \(K_i\) and multiply
by \(e_i\). The main terms sum to \(M(A)\). The total error is
\[
 \ll_\delta
 \left(\sum_i e_i\log D_i+n\right)x^{-\delta/2}
 +n x^{-1/2}\log x
 +\frac{n\log|\Delta_A|}{x}.
\]
Lemma~\ref{lem:discriminants} proves \eqref{eq:factor-average}.
\end{proof}

We next state the part of the rank-distribution theorem of
Ferber, Jain, Sah, and Sawhney
\cite[Theorem~1.2]{FJSS} that is needed here.

\begin{theorem}
\label{thm:rank}
There is an absolute constant \(\eta>0\) such that, for every prime
\(2<p\leq\exp(\eta n^{1/4})\), every \(\lambda\in\F_p\), and
\(k\in\{0,1\}\),
\[
 \Prob\left(
 \dim_{\F_p}\ker(\overline A_n-\lambda I_n)=k
 \right)
 =
 \frac{\alpha_p}{\prod_{j=1}^k(p^j-1)}
 +O\left(\exp\left(-\frac{\eta n}{\log p}\right)\right).
\]
Here \(\alpha_p=\prod_{j=0}^\infty(1-p^{-(2j+1)})\).
The implied constant is absolute and the error is uniform in all
the displayed parameters.
\end{theorem}

\begin{lemma}
\label{lem:expectation}
For every prime in the range of Theorem~\ref{thm:rank},
\begin{equation}
\label{eq:expectation}
 \E S_{A_n}(p)
 \leq 1+C\left(
       \frac{n}{p^2}
       +np\exp\left(-\frac{\eta n}{\log p}\right)
       \right),
\end{equation}
where \(C>0\) is absolute.
\end{lemma}

\begin{proof}
Fix \(\lambda\in\F_p\), and abbreviate
\[
 \kappa=\dim_{\F_p}\ker(\overline A_n-\lambda I_n),
 \qquad
 \varepsilon=\exp\left(-\frac{\eta n}{\log p}\right).
\]
Write
\[
 \beta_p=\frac{\alpha_p}{1-p^{-1}}
         =\prod_{j=1}^\infty(1-p^{-(2j+1)}).
\]
Since \(p\geq3\),
\[
 0\leq1-\beta_p
 \leq\sum_{j=1}^\infty p^{-(2j+1)}
 =\frac{p^{-3}}{1-p^{-2}}
 \leq\frac98p^{-3}.
\]
The two cases of Theorem~\ref{thm:rank} now give
\[
 \begin{aligned}
 \Prob(\kappa\geq1)
 &=1-\alpha_p+O(\varepsilon)
 \leq p^{-1}+Cp^{-3}+C\varepsilon,\\
 \Prob(\kappa\geq2)
 &=1-\alpha_p-\frac{\alpha_p}{p-1}+O(\varepsilon)
 =1-\beta_p+O(\varepsilon)
 \leq Cp^{-3}+C\varepsilon.
 \end{aligned}
\]
Use the elementary inequality
\[
 \kappa\leq
 \ind_{\{\kappa\geq1\}}+(n-1)\ind_{\{\kappa\geq2\}}
\]
to obtain
\[
 \E\kappa\leq p^{-1}+Cnp^{-3}+Cn\varepsilon.
\]
Summing over \(\lambda\in\F_p\) proves \eqref{eq:expectation}.
\end{proof}

We now prove Theorem~\ref{thm:main}.

\begin{proof}
Fix \(\delta=1/32\). Theorem~\ref{thm:zero-free} verifies the
zero-free hypotheses in Proposition~\ref{prop:factor-average}
for every realization of \(A_n\).
For sufficiently large \(n\), put
\begin{equation}
\label{eq:choice-x}
 x=\exp\left(\frac{\eta}{2}n^{1/4}\right).
\end{equation}
Every prime contributing to \(Z_{A_n}(x)\) then satisfies
\[
 2<p,\qquad x/2\leq p\leq x<\exp(\eta n^{1/4}).
\]
By \eqref{eq:expectation},
\[
 \E S_{A_n}(p)
 \leq1+O\left(
       nx^{-2}
       +nx\exp\left(-\frac{\eta n}{\log x}\right)
       \right)
\]
uniformly on this support. Lemma~\ref{lem:prime-average} for
\(K=\Q\) gives
\[
 \frac1x\sum_p\log p\,w(p/x)
 =1+O_\delta\left(x^{-\delta/2}+x^{-1/2}\log x\right).
\]
All the weights are nonnegative. Taking expectations in
\eqref{eq:factor-average} and using the last two estimates yields
\begin{equation}
\label{eq:final-error}
 \begin{split}
 0\leq\E M(A_n)-1\ll_\delta{}&
 n^2\log(2n)x^{-\delta/2}
 +n x^{-1/2}\log x\\
 &+n^3\log(2n)x^{-1}
 +nx^{-2}
 +nx\exp\left(-\frac{\eta n}{\log x}\right).
 \end{split}
\end{equation}

For the choice \eqref{eq:choice-x}, the first term on the right
of \eqref{eq:final-error} is
\[
 n^2\log(2n)
 \exp\left(-\frac{\delta\eta}{4}n^{1/4}\right).
\]
It is bounded by \(C\exp(-c n^{1/4})\) after decreasing \(c>0\).
The next three terms satisfy bounds of the same form. The last
term equals
\[
 n\exp\left(\frac{\eta}{2}n^{1/4}-2n^{3/4}\right)
\]
and is smaller still.
Finally, \eqref{eq:indicator} gives
\[
 \Prob(\chi_{A_n}\text{ is reducible over }\Q)
 \leq\E M(A_n)-1
 \leq C\exp(-c n^{1/4}).
\]
Increasing \(C\) covers the finitely many remaining values of \(n\).
\end{proof}

\begin{remark}
Only totally real fields occur in this argument. More generally, if
one assumes a common zero-free half-plane
\(\Re s>1-\delta\), for a fixed \(0<\delta\leq1/2\), only for
Dedekind zeta functions of totally real number fields, the proof
gives the same conclusion with constants depending on \(\delta\).
No independence between different primes or different values of
\(\lambda\) is needed: the probabilistic step uses only linearity
of expectation.
\end{remark}

\end{document}